\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=148mm,textheight=232mm,headheight=14pt,headsep=7mm,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{17,52,86}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true,
pdftitle={Superspecial reduction of abelian surfaces with quaternion multiplication}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathfrak H}
\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathbf A}
\newcommand{\T}{\mathcal T}
\newcommand{\ol}{\overline}
\newcommand{\wh}{\widehat}
\newcommand{\fr}{\mathfrak}
\newcommand{\op}{\mathrm{op}}
\newcommand{\cyc}{\mathrm{cyc}}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\nrd}{nrd}
\DeclareMathOperator{\trd}{trd}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\im}{im}

\newcommand{\iso}{\simeq}
\newcommand{\mats}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\dio}[2]{\href{https://doi.org/#1}{#2}}
\allowdisplaybreaks[1]
\title[Superspecial reduction of QM surfaces]{Superspecial reduction of abelian surfaces\\ with quaternion multiplication}
 \author{Jiangwei Xue}

\address{School of
  Mathematics and Statistics, Wuhan University, Luojiashan, 430072,
  Wuhan, Hubei, P.R. China}

\email{xue\_j@whu.edu.cn}

\date{22 December 2026}
\subjclass[2020]{11G10, 11G18, 11R52, 14G35}
\keywords{Abelian surfaces, supersingular primes, quaternion multiplication, Shimura curves, complex multiplication}
\begin{document}
\begin{abstract}
  Let $A$ be an abelian surface over a number field with a real
  embedding.  Suppose that its geometric endomorphism algebra contains
  an indefinite quaternion algebra over $\Q$. We prove that infinitely
  many reductions of $A$ are superspecial, that is, geometrically
  isomorphic to a product of supersingular elliptic curves. In the division algebra case with no
  extra endomorphisms we can require the residue characteristic to be
  inert in a prescribed member of an infinite family of imaginary
  quadratic fields, with additional simultaneous quadratic nonresidue
  conditions. This
  generalizes the classical result of Elkies for elliptic curves, as
  well as the results of Jao, Sadykov, Baba--Granath, and  Chen for abelian
  surfaces with quaternion multiplication, which were established under various additional global and
local hypotheses. 
\end{abstract}
\maketitle
\markboth{Superspecial reduction of QM surfaces}{Superspecial reduction of QM surfaces}

\section{Introduction}

Let $L$ be a number field and let $A/L$ be an abelian surface. At a
finite place $v$ of good reduction write $A_v$ for the special fibre of
its abelian scheme over the local ring. We call the reduction
\emph{supersingular} if $A_v$ is geometrically isogenous to a product
of two supersingular elliptic curves, and \emph{superspecial} if it is
geometrically isomorphic to such a product. Here an elliptic curve in
characteristic $p$ is supersingular if it has no nonzero geometric
point of order $p$. Put
\[
 \Sigma(A)=\{p\text{ rational prime}:\text{ for some good }v\mid p,
                       \ A_v\text{ is superspecial}\}.
\]
In particular there is no restriction on the residue degree of $v$.

Write $\End^0_{\ol L}(A)=\End_{\ol L}(A)\otimes_{\Z}\Q$, where $\ol L$
is an algebraic closure of $L$. We say that $A$ has \emph{quaternion
multiplication} (QM) by $B$ if there is a unital embedding
$B\hookrightarrow\End^0_{\ol L}(A)$ of a quaternion algebra over $\Q$
which is indefinite, that is, $B\otimes_{\Q}\R\iso M_2(\R)$. We allow
$B=M_2(\Q)$. For an embedding $\iota:L\hookrightarrow\C$, let
$A_\iota=A\otimes_{L,\iota}\C$ and let $\bar\iota$ be its conjugate
embedding.

\begin{theorem}\label{main}
Suppose $A$ has QM by $B$. If $A_\iota$ and $A_{\bar\iota}$ are
isogenous over $\C$ for some $\iota$, then $\Sigma(A)$ is infinite.
In particular this holds whenever $L$ has a real embedding.
\end{theorem}

No field of definition for the action of $B$, choice of polarisation,
or local condition at the primes ramified in $B$ is required.
An isomorphism with the complex conjugate as an unpolarised abelian variety
suffices, even when no real model has been chosen.

\begin{corollary}\label{ell}
If an elliptic curve $E/L$ is isogenous to its complex conjugate at
some embedding, it has infinitely many supersingular places.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{main} to $E^2$ with its matrix action, discarding
the finitely many rational primes below bad places of $E$. At each
resulting place the reduction of the square is the square of the
reduction, so each factor has trivial geometric $p$-torsion.
\end{proof}

Here is a refinement for a division algebra. Write $D$ for the reduced
discriminant of $B$, the product of its finite ramified primes. For
$u,v\in\Q^\times$, $(u,v)_{\Q}$ denotes the algebra with generators
$i,j$ and relations $i^2=u$, $j^2=v$, $ij=-ji$.

\begin{theorem}\label{inert}
Under the hypotheses of Theorem~\ref{main}, suppose further that
$\End^0_{\ol L}(A)=B$ is a division algebra. There is a squarefree
integer $m>1$ with the following property. For every positive squarefree
integer $d$ satisfying
\begin{equation}\label{admiss}
                            B\iso(m,-d)_{\Q},
\end{equation}
infinitely many primes in $\Sigma(A)$ are inert in $K_d=\Q(\sqrt{-d})$.
There are infinitely many such fields even if one requires every
prime in a given finite set of primes not dividing $D$ to split in $K_d$.

More precisely, for each $d$ as in \eqref{admiss} there is a finite
set $\T_d$ of primes such that, for any finite set $\mathcal R$
of primes $r\notin\T_d$ with $r\equiv-1\pmod{16mDd}$,
infinitely many $p\in\Sigma(A)$ are inert in $K_d$ and satisfy
$(p/r)=-1$ for every $r\in\mathcal R$. Here $(\cdot/r)$ is the
Legendre symbol.
\end{theorem}

The field in Theorem~\ref{inert} is fixed before the primes of
reduction are sought. The integer $m$ comes from a rational
antilinear symmetry on homology. The exceptions in $\T_d$ arise in
separating the real conjugates of a point on a Shimura curve.
The freedom to force splitting of primes in $K_d$ does not extend
to arbitrary local types. For example, if $q\mid m$ and $q\nmid D$,
inertness of $q$ in $K_d$ would prevent $m$ from being a norm
from the unramified quadratic extension of $\Q_q$, since $v_q(m)=1$.
Interchanging the generators in \eqref{admiss} contradicts the
splitting criterion \cite[Main Theorem~5.4.4(vi)]{Voi} at $q$.

For instance, under the hypotheses of Theorem~\ref{inert}, suppose
that $D=6$ and that the symmetry constructed
in \eqref{j} gives $m=2$. Then one may take $d=3$, obtaining
infinitely many $p\equiv2\pmod3$ in $\Sigma(A)$. Indeed $(2,-3)_\Q$
is split at infinity and at every odd prime different from $3$,
where both entries are units. At $3$ the unramified quadratic extension
$\Q_3(\sqrt2)$ has only norms of even valuation, so $-3$ is not a norm
and the algebra ramifies. Hilbert reciprocity
forces ramification at $2$, giving the required algebra by the
classification of quaternion algebras \cite[Main Theorem~14.1.3]{Voi}.
Here $m$ is an extra datum. The discriminant alone does not specify
the symmetry.

\subsection{Earlier work}
Elkies proved the infinitude of supersingular primes for elliptic
curves over number fields of odd degree, in particular over $\Q$
\cite[Theorem~2]{Elk87}, and then over number fields with a real
place \cite{Elk89}. His argument detects a prime by comparing the
reduction of a fixed elliptic curve with that of an elliptic curve
with complex multiplication (CM). Jao \cite[Theorem~1.1]{Jao05} proved
infinitude for elliptic curves $E$ in a pair parametrised by a rational
point of the Atkin--Lehner quotient $X_0(q)/w_q$ for
$q\in\{3,5,7,11,13,19\}$, excluding supersingular reduction of $E$
at $q$. In Corollary~\ref{ell} the isogeny with the conjugate can have
arbitrary degree.

For accounts of the work on quaternionic surfaces in the theses
of Jao \cite{Jao03} and Sadykov \cite{Sad}, see the introduction to
\cite{BG} and \cite[\S1.3]{Che25}.
Baba and Granath \cite[Theorem~1]{BG} treated genus two Jacobians
with multiplication by a maximal order of discriminant $6$, rational
field of moduli and potentially smooth stable reduction at $2$ and $3$.
Chen \cite[Theorems~1.1 and 1.2]{CheQM} allows a field of moduli with
a real embedding and weakens the local hypotheses. For a conditional
result in discriminant $10$ see \cite[Theorem~1.1]{Beck}.

Of particular relevance is Chen's treatment of positive genus for
certain Kuga--Satake families over Shimura curves
\cite[Theorem~1.1 and Remarks~1.2--1.3]{CheHG}.
In that setting the totally real ground field of the quaternion
algebra is different from $\Q$ and the algebra is split at all finite
places. For a non-CM point Chen assumes that, at a suitable real
embedding, its real conjugates are not invariant under a particular
dyadic Hecke involution. His principal divisor is supported on the
Hecke orbit of that point and he evaluates on varying CM cycles.
Our function has prescribed divisor \emph{modulo two} on CM orbits
and is evaluated on varying Hecke fibres of the given point.
Proposition~\ref{isolate} below isolates a sign change for one real
conjugate by choosing the order and varying the conductor.
The description of the two real directions at a
split prime and the use of changes of sign are closely related to
\cite[Lemmas~3.5, 3.7, 4.11, 4.13, 4.16 and Proposition~4.18]{CheHG}.

\subsection{Outline}
On a smooth projective curve, the finiteness of the Picard group
modulo two permits us to prescribe odd orders at four closed points
chosen from an infinite sequence. We choose them so that the resulting
function is a local norm at every prime in a given finite set
(\S\ref{sign}). On the full normaliser quotient of a Shimura curve,
a prime dividing a CM conductor supplies the required quadratic
subfield of the residue field (\S\ref{curves}). This step allows the
finite set to include all primes of bad reduction.

The isogeny in Theorem~\ref{main} gives, in the non-CM case, a real point of such a
quotient (\S\ref{surface}). A coincidence in reduction between its
Hecke orbit and a chosen CM orbit at an inert prime outside a fixed
finite set forces superspecial reduction (\S\ref{reduction}). At inert
primes failing one of the extra nonresidue conditions, the CM
residue fields themselves supply a local norm argument. Finiteness of
the desired primes would therefore force the product of our function
over each admissible rational Hecke cycle to be positive.
The central geometric issue is cancellation between real conjugates.
We construct CM points for which one real branch changes sign and
all the competing branches are continuous (\S\ref{isolation}).
Independent prime powers in the Hecke correspondence move the branches
through a product of circles, contradicting positivity
(\S\ref{contradiction}).

\subsection{Conventions}
We fix $\ol\Q\subset\C$ and denote complex conjugation by $c$.
For a number field $K$ write $\OO_K$ for its ring of integers,
$\Delta_K$ for its discriminant and $\Nm_{K/\Q}$ for the field norm.
We write $\Nm\fr a$ for the absolute norm of an integral ideal
$\fr a$ and use $\Nm_{E/k}$ for the norm of any finite field
extension or finite \'etale algebra $E/k$. The symbols $M_n(k)$,
$\GL_n(k)$ and $\PGL_n(k)$ denote matrices, invertible matrices
and their projective group. For an abelian group $G$ we write $G[n]$
for its $n$-torsion. Subscript $p$ on a rational algebra or a lattice means tensor
product with $\Q_p$ or $\Z_p$, respectively. Thus $K_p$ may be a
product of fields. For a local field $E$, $\OO_E$ is its valuation
ring, $\kappa_E$ its residue field and $v_E$ the valuation taking
value one on uniformisers. We use $v_p$ for $\Q_p$ and $\F_p$ for
its residue field. An overline on a field denotes an algebraic
closure. A superscript $\op$ denotes the opposite algebra. We use the standard forms of weak approximation,
Dirichlet's theorem, the unit theorem, Chebotarev's theorem and
class field theory \cite[Chapters~I, II, V--VII]{Neu},
\cite[Chapter~VI, \S4]{Ser}. For a field $k$ and a variety $X$
over $k$, $X_{k'}$ denotes extension of scalars to $k'$ and $k(X)$
its function field when $X$ is integral.

\section{Local norms and real signs on a curve}\label{sign}

Let $X/\Q$ be a smooth projective geometrically integral curve and
$K$ an imaginary quadratic field. A closed point $Y$ has residue
field $\Q(Y)$ and will also denote the corresponding prime divisor.
Say that $Y$ \emph{splits $K$ at $p$} if $K\otimes_{\Q}E\iso E\times E$
for each field factor $E$ of $\Q(Y)\otimes_{\Q}\Q_p$.
For a nonzero rational function $f$ put
\[
  \mathcal D(f)=\{Y:\ord_Y(f)\text{ is odd}\}.
\]
The order is signed, so this set can include poles. A norm from a split
quadratic algebra is the product of the two coordinates.

\begin{lemma}\label{norm}
Let $S$ be a finite set of rational primes. Given infinitely many
distinct closed points $Y$ splitting $K$ at each $p\in S$, there exists
$f\in\Q(X)^\times$ such that $\mathcal D(f)$ consists of four of
these points and $f$ is a norm from $K\otimes_\Q\Q_p(X)$ to $\Q_p(X)$
for all $p\in S$.
\end{lemma}
\begin{proof}
Let $J$ be the Jacobian of $X$. We use $\Pic(X)$ for line bundles on
$X$ itself. Its degree-zero subgroup injects into $J(\Q)$, which is
finitely generated by Mordell--Weil \cite[Theorem~C.0.1]{HS}. Since the image of the
degree is a subgroup of $\Z$, $\Pic(X)/2\Pic(X)$ is finite.
One class of the given closed points thus occurs infinitely often.
Choose infinitely many disjoint pairs $Y,Y'$ of points in the same
class modulo two. For each pair choose $g\in\Q(X)^\times$ satisfying
\[
             \divi(g)=Y-Y'+2D_g
\]
with $D_g$ a divisor on $X$. Here a line bundle is represented by the
divisor of any nonzero rational section.

Fix $p\in S$ for which $M=K_p$ is a field, and put $k=\Q_p$.
Write $\pi:X_M\to X_k$ for the projection. Over $k$ we can write
$\divi(g)=\pi_* C_g$. Indeed a point which splits in the constant
extension has two preimages of relative degree one, and every point
which stays prime has even coefficient. Also
$\deg_k(\pi_*C_g)=2\deg_M C_g$, so that $C_g$ has degree zero.

Let $H\subset J(M)$ be the subgroup represented by line bundles of
degree zero on $X_M$. Choose a closed point of $X_M$
of degree $b$. Then $bJ(M)\subset H$. Over its residue field a rational
point rigidifies the Picard functor \cite[\S8.1]{BLR}. Pulling a class
back to this field and taking the norm of a representing line bundle
adds its $b$ conjugates, giving $b$ times the class. Multiplication by
$2b$ on the compact $p$-adic Lie group $J(M)$ has invertible
differential, hence open image of finite index. Since
$2bJ(M)\subset 2H\subset H\subset J(M)$, the group $H/2H$ is
finite even when $X_M(M)$ is empty.

If $C_g$ and $C_{g'}$ have the same class in $H/2H$, write
$C_g-C_{g'}=2D'+\divi(u)$ for a divisor $D'$ on $X_M$ and
$u\in M(X)^\times$. Pushing forward and using the divisor formula
for a norm shows that
$g/(g'\Nm_{M(X)/k(X)}u)$ has even divisor. The classes modulo squares
of functions with even divisor form a finite group. In fact the map
given by half the divisor has image in $\Pic(X_k)[2]\subset J(k)[2]$
and kernel the constant square classes $k^\times/k^{\times 2}$.
Indeed, if the half-divisor is principal, division by the square
of a generator leaves a constant, and $k$ is algebraically closed
in $k(X)$ by geometric integrality. Both groups are finite, the
latter by the local square theorem.
As squares are norms, our functions $g$ represent only finitely many
classes modulo norms at $p$. Taking two with the same classes
simultaneously at the finitely many primes and dividing gives $f$.
Their pairs are disjoint, so all four orders remain odd.
\end{proof}

A geometric point is reduced at $p$ after choosing an
embedding $\ol\Q\hookrightarrow\ol{\Q}_p$. Properness makes reduction
defined over a finite extension. For Galois-stable sets we include all
geometric points in taking the reduction.

\begin{lemma}\label{positive}
Suppose $S$ contains all ramified primes of $K$ and $X$ has a smooth
proper model with geometrically integral fibres away from $S$. Let
$f$ satisfy the local norm conditions of Lemma~\ref{norm}. Let $Z$
be a finite Galois-stable multiset in $X(\ol\Q)$ of even cardinality,
avoiding the zeros and poles of $f$. At each $p\notin S$ inert in
$K$, assume at least one of the following conditions holds.
\begin{enumerate}
\item The reductions of $Z$ and of the points of $\mathcal D(f)$
are disjoint.
\item Every $Y\in\mathcal D(f)$ splits $K$ at $p$.
\end{enumerate}
Then $\prod_{z\in Z} f(z)>0$.
\end{lemma}

\begin{proof}
Put $P=\prod_{z\in Z}f(z)\in\Q^\times$. For a prime $p$ with $K_p$
a field, decompose $Z$ into local Galois orbits. An orbit with
representative $z$ contributes
$\Nm_{E/\Q_p} f(z)$, where $E=\Q_p(z)$.
If $E$ contains $K_p$ the contribution is a norm from $K_p$ by
transitivity. Otherwise, at $p\in S$, write $f$ as a function-field
norm. There is only one point above the local closed point of $z$ in
the constant quadratic extension. The function being normed is a
unit there since its norm is a unit. Evaluation exhibits $f(z)$ as a
norm from $EK_p$ to $E$. Taking norms down through $K_p$ proves the
assertion at all $p\in S$.

Now take an inert $p\notin S$. Let $b_p$ be the order of $f$ along
the unique special fibre and put $u=p^{-b_p}f$. Write $R$ for the
local ring of the $\Z_p$-model at the image of the closed point of
$\operatorname{Spec}\OO_E$ under the morphism induced by $z$.
This regular local ring is factorial \cite[Tag~0AG0]{Stacks}. The
vertical component has multiplicity one in the divisor of $p$, by
smoothness. Hence each height-one prime of $R$ occurring to odd
order in $u$ is horizontal. Its generic point lies over a
$Y\in\mathcal D(f)$, with residue field a factor of
$\Q(Y)\otimes_\Q\Q_p$. Here extension of the constant field preserves
orders since the residue extensions are separable. The closure of this
generic point is the image of the spectrum of the valuation ring of
that factor. Indeed the latter maps to the model by properness, with
closed image by finiteness over $\Z_p$ and separatedness of the model.
Thus the closed point of $R$ is a reduction of $Y$.

In case (1) no such prime occurs. Then $u$ is a unit of $R$ times a
square in its fraction field. The square root of the square factor
is a unit at the generic image of $z$, since $u$ is. Evaluating there
gives $v_E(u(z))$ even.

In case (2) write $f_E=[\kappa_E:\F_p]$. We have
\[
 v_p\bigl(\Nm_{E/\Q_p}u(z)\bigr)=f_E v_E(u(z)),
\]
so only odd $f_E$ need be considered. The residue field of $R$
then has odd degree over $\F_p$ as well. The finite \'etale algebra
$R'=R\otimes_{\Z_p}\OO_{K_p}$ is local, since its residue algebra is
a field. Thus $R'$ is again regular and factorial. Each horizontal
prime occurring to odd order splits into two height-one primes in
$R'$ by (2) at its generic point. A generator of either has norm of
order one at that prime of $R$ and zero at every other height-one
prime. For an even coefficient use the corresponding half power of
a generator downstairs. Allowing negative exponents gives
\[
 u=e\,g\,\sigma(g),\qquad e\in R^\times,\qquad
 g\in\operatorname{Frac}(R')^\times ,
\]
where $\sigma$ is the nontrivial automorphism over $R$. In fact after
these factors are removed the divisor downstairs is zero.

The generic image of $z$ has a unique point above it with residue
field $EK_p$, as $EK_p/E$ is unramified quadratic. The divisor of
$g$ is supported over that of $u$, so $g$ is a unit at this point.
The map $R\to\OO_E$ extends equivariantly to $R'\to\OO_{EK_p}$.
Evaluating the displayed identity now gives a unit of $\OO_E$
times a norm from $EK_p$. Thus $v_E(u(z))$ is even, including when
several horizontal components meet at the special point.

Consequently $v_p(P)\equiv b_p\# Z\equiv0\pmod 2$, because
$v_p(\Nm_{E/\Q_p}p)=[E:\Q_p]$. This is the norm criterion for the
unramified quadratic extension. At split primes the norm is surjective.
By the product formula for the Hilbert symbols $(\Delta_K,P)_v$
over all places $v$ of $\Q$ \cite[Chapter~III, \S\S1--2]{Ser}, $P$ is a norm
from $\C^\times$ at infinity. Hence $P>0$.
\end{proof}

\section{The normaliser quotient and CM fields of definition}\label{curves}

Fix a real splitting $B_{\R}\iso M_2(\R)$, induced by a rational
splitting when $D=1$. Write $\nrd$ and $\trd$
for reduced norm and trace, which become determinant and trace in
a splitting, and $b^*=\trd(b)-b$ for the canonical involution.
We write $g w=(a w+b)/(c_0 w+d)$ for the action of a matrix
$g=\mats{a}{b}{c_0}{d}$ by fractional linear transformations. Put
$\HH=\{z\in\C:\operatorname{Im}z>0\}$ and
$\HH^\pm=\C\setminus\R$.

\subsection{Levels and the analytic quotient}
Let $N\ge1$ be squarefree and prime to $D$. Let $\OO\subset B$ be an
Eichler order of level $N$. Thus $\OO$ is a full $\Z$-lattice and a
unital ring, maximal locally away from $N$. At $p\mid N$ it is, in
a suitable splitting, the order in $M_2(\Z_p)$ with upper right entry
in $p\Z_p$. Define
\[
 \Gamma=\OO^1=\{u\in\OO^\times:\nrd(u)=1\},\qquad
 \Gamma^*=\{g\in B^\times:g\OO g^{-1}=\OO,\ \nrd(g)>0\}/\Q^\times .
\]
We use $\Gamma$ also for its action, whose kernel is $\{\pm1\}$.
We denote its projective image by $\im(\Gamma)$.

We recall the local normalisers, using
\cite[Proposition~13.3.4, (23.2.4), (23.2.8) and Proposition~23.4.14]{Voi}.
At a maximal split prime the
local normaliser is $\Q_p^\times\OO_p^\times$. At a level prime this
group has index two in the normaliser, the other coset being
represented by $\mats{0}{p}{1}{0}$. At a division prime every element
of $B_p^\times$ normalises the unique maximal order, whose nonzero
elements have nonnegative norm valuation and exhaust all such elements.
Consequently a rational normaliser of either sign can be scaled by
$\Q^\times$ to have absolute reduced norm a positive divisor of $DN$,
and this representative belongs to $\OO$. In fact at split primes
the local scalar then has valuation zero. The principality theorem for
indefinite Eichler orders over $\Q$ gives a generator for every locally
principal right or left fractional ideal, and there exists
$\epsilon\in\OO^\times$ of norm $-1$ \cite[Examples~28.5.16, 28.5.20
and 28.6.5]{Voi}. Thus one can demand positive generator norm.

Write $\A_f$ for the finite adeles of $\Q$,
$\wh{\Z}=\prod_p\Z_p$, $\wh B=B\otimes_\Q\A_f$ and
$U=(\OO\otimes_\Z\wh\Z)^\times$. For an order or quadratic field a
hat will have the analogous meaning. For a compact open subgroup
$U_1\subset\wh B^\times$ we denote the class of $(w,g)$ by
$[w,g]_{U_1}$, omitting the subscript at $U$. We use the left
diagonal action of $B^\times$ and the right action of the level
on the finite coordinate. At level $U$ we have
\begin{equation}\label{double}
 B^\times\backslash\bigl(\HH^\pm\times\wh B^\times/U\bigr)
                \ \iso\ \Gamma\backslash\HH .
\end{equation}
In fact for $g\in\wh B^\times$ the right ideal
$B\cap g\wh{\OO}$ is locally principal. A generator $\xi$ gives
$gU=\xi U$, so $[w,g]=[\xi^{-1}w,1]$. We can choose the sign of
$\nrd(\xi)$ to put $\xi^{-1}w$ in $\HH$. Two such representatives
differ by an element of $\OO^\times$ of positive norm, hence of $\Gamma$.

\subsection{Canonical models and the real structure}\label{tower}
Let $\mathcal G$ denote the algebraic group of units of $B$. We
describe the embedding of its Shimura datum in a Siegel datum and
keep track of the integral lattice. For $w\in\HH^\pm$
put $v_w=(w,1)^t$. We fix the homological convention
\[
 h_w(a)v_w=\bar a v_w,\qquad h_w(a)\bar v_w=a\bar v_w
                         \qquad(a\in\C^\times).
\]
Thus the real Hodge homomorphism at $w=i$ sends $a=x+iy$ to
$\mats{x}{y}{-y}{x}$, as in \cite[Example~5.24]{Mil}. The
cocharacter $t\mapsto h_{w,\C}(t,1)$, obtained by complexifying
the real algebraic torus $\operatorname{Res}_{\C/\R}\mathbf G_m$
and taking its first factor, has weights $0,1$ on the indicated
lines. This conjugacy class is determined by the unordered pair of
weights, so it is rational and the reflex field is $\Q$.
Here $\mathbf G_m$ denotes the multiplicative group and
$\operatorname{Res}$ the restriction of scalars.

Fix a maximal order $\OO_0\supseteq\OO$. We give a faithful
representation $\rho$ on a rational vector space $V_0$ with a lattice
$\Lambda$ and a perfect alternating form $\psi$ on $\Lambda$.
Put $J_w=\rho(h_w(i))$. We use the positivity convention
$\psi(b,J_w b)>0$ for $b\ne0$ in $V_0\otimes\R$ and $w\in\HH$
\cite[(40)]{Mil}.

\smallskip\noindent
\emph{Division case.} Put $V_0=B$, $\Lambda=\OO_0$. Choose
$\mu\in\OO_0$ with $\mu^2=-D$ by \cite[43.6.6]{Voi}. Set
\[
 \rho(g)b=b g^*,\qquad
 \psi(b,b')=D^{-1}\trd\bigl(\mu b(b')^*\bigr).
\]
The involution reverses products, so $\rho$ is a homomorphism.
It is faithful, and $g^*g=\nrd(g)$ gives its similitude multiplier.
The form is alternating since $\trd(\mu)=0$. It is integral by
\cite[Lemma~43.6.7]{Voi}. The absolute determinant of the trace
pairing is $D^2$, the involution preserves the lattice and left
multiplication by $\mu$ has determinant $D^2$. The factor $D^{-1}$
in rank four therefore makes the form perfect. The action of
$\rho(U)$ preserves $\wh{\Lambda}=\Lambda\otimes\wh\Z$, since
$\OO_0$ is closed under the involution.

Under the real linear isomorphism $B_\R\to\C^2$, $b\mapsto b v_w$,
we have
\[
                    \bigl(\rho(h_w(a))b\bigr)v_w=a\,b v_w .
\]
Indeed $h_w(a)^*v_w=a v_w$. To check the sign, put
$J=\mats{0}{-1}{1}{0}$, so $J_i b=bJ$ and $b^*=-Jb^tJ$.
In the real splitting this gives
\[
          D\,\psi(b,J_i b)=\operatorname{tr}\bigl((-J\mu)b b^t\bigr).
\]
Since $\trd(\mu)=0$, the matrix $-J\mu$ is symmetric of determinant $D$. Choose the sign of
$\mu$ to make it positive definite. For $w=g i$ with $g\in B_\R^\times$ of positive norm,
$J_w=\rho(g)J_i\rho(g)^{-1}$, so positivity holds throughout $\HH$.
This calculation fixes the sign when passing from the convention
$\psi(J_w b,b)>0$ of \cite[Definition~43.4.9 and Lemma~43.6.16]{Voi}
to ours.

\smallskip\noindent
\emph{Split case.} Here $\mathcal G=\GL_2$. Write
$\OO_0=P M_2(\Z)P^{-1}$ with $P\in\GL_2(\Q)$ of positive determinant.
Indeed $\OO_0$ is contained in the endomorphism ring of the lattice
generated by $\OO_0\Z^2$ and equality follows from maximality.
Take a positively oriented basis of this lattice as the columns of
$P$. Use the standard representation on $V_0=\Q^2$, with
$\Lambda=P\Z^2$ and $\psi(u,v)=-\det(u,v)/\det P$. The multiplier
is the determinant and $U$ preserves $\wh{\Lambda}$. At $w=i$ we
have $J_i=-J$ in the above matrix notation, giving the required
positivity, which transports to all $w\in\HH$. In complex coordinates
the map
\[
               (u_1,u_2)^t\longmapsto u_1-wu_2
\]
intertwines $h_w(a)$ with multiplication by $a$, since the row
vector $(1,-w)$ annihilates $v_w$.

\smallskip\noindent
\emph{The canonical tower.} In both cases $J_w$ preserves $\psi$
and $J_{\bar w}=-J_w$. Thus $\rho$ embeds the datum in the Siegel
datum of $(V_0,\psi)$, whose two signs of definiteness correspond
to the two half-planes on our curve. In the division case the
image in the group of symplectic similitudes is cut out by
$T(b)=bT(1)$ for all $b$, with inverse $T\mapsto T(1)^*$.
In the split case the group map is an isomorphism. The Siegel
tower has a canonical model over $\Q$ by \cite[\S\S1.8.1 and
2.11(a)]{Moo}. Consequently our tower has a canonical model over
$\Q$ by \cite[Proposition~14.14]{Mil}. The map of towers is a closed
immersion over $\Q$ by \cite[Theorem~5.16 and Remark~13.8]{Mil}
and \cite[\S\S1.6.2 and 2.5]{Moo}. We only use injectivity on compatible systems
of complex points. At a particular coarse level the map can identify
distinct points. For the classical description at maximal level
see \cite[Main Theorem~I (3.2)]{Shi} and \cite[\S43.8]{Voi}.

Here and below level maps and right translations on the finite coordinate
with compatible levels are defined over $\Q$
\cite[Theorem~13.6]{Mil}. To include arbitrary levels, first use
a sufficiently small open normal subgroup $U'\subset U$ and take
the finite quotient by $U/U'$ acting by right translation
\cite[Remark~5.29(c) and \S14]{Mil}. For a translation by $a$ from
level $U_1$ to $U_2$ with $a^{-1}U_1 a\subset U_2$, choose small
normal levels $U'_i\subset U_i$ satisfying the same inclusion.
The map to level $U_2$ from level $U'_1$ is invariant under
$U_1/U'_1$, giving the asserted descent. These maps on the open
curves are finite. Indeed one can translate to reduce to an inclusion
of levels, and a common normal sublevel then presents the two curves
as finite group quotients. In the split case the maps extend over
the smooth compactifications by properness and carry cusps to cusps,
as on each component the analytic map acts by a rational fractional
linear transformation on $\mathbf P^1(\Q)$.

Let $X_\OO=X_0^D(N)$ denote the smooth projective curve over $\Q$
obtained in this way at level $U$. For $D>1$ the quotient is already
compact by \cite[Main Theorem~38.4.3]{Voi}. Formula \eqref{double}
shows that the curve is geometrically connected, hence geometrically
integral. The quotient of a smooth curve by a finite group in
characteristic zero is again smooth, by normality in dimension one.

The full Atkin--Lehner group
$W=\Gamma^*/\im(\Gamma)$ acts over $\Q$, since the action of a
positive rational normaliser is finite right translation by its inverse.
Indeed, for a representative $\eta$ one has
$[w,\eta^{-1}]=[\eta w,1]$, and the unit of norm $-1$ identifies
the quotient of the full normaliser by $\Q^\times\OO^\times$
with $W$. For this finite group see
\cite[Example~28.9.10 and Corollary~28.9.21]{Voi}.
Let
\[
              X=X_\OO/W,\qquad [w]\in X(\C)
\]
denote the quotient curve and the image of $w\in\HH$, respectively.
This is a smooth projective geometrically integral curve, with
noncuspidal locus $\Gamma^*\backslash\HH$ over $\C$.

\smallskip\noindent
\emph{Complex conjugation.} At each level its action is
\begin{equation}\label{towerc}
                c[w,g]_{U_1}=[\bar w,g]_{U_1}.
\end{equation}
This follows from \cite[\S2.2, p.~5]{BlG} since the reflex field
is real and $h_w(\bar a)=h_{\bar w}(a)$, with passage from small levels
by the finite quotients above. We verify the formula also on the
Siegel tower to make explicit the role of the finite coordinate.

Consider first the compatible system $[w,1]$ with $w\in\HH$.
For $n\ge3$ take the principal congruence subgroup of level $n$
in the stabiliser of $\wh\Lambda$ in the finite adelic group of
symplectic similitudes. Its Siegel moduli problem allows all Weil
pairing multipliers \cite[\S6, pp.~74--75]{Mil},
\cite[Notations, p.~4]{Moo}. The image is the complex torus
$(V_{0,\R},J_w)/\Lambda$, with form $\psi$ and marking
\[
 \Lambda/n\Lambda\longrightarrow n^{-1}\Lambda/\Lambda,\qquad
             v\bmod n\Lambda\longmapsto v/n\bmod\Lambda .
\]
In the same real coordinates its conjugate has complex structure
$-J_w$ and alternating form $-\psi$, with the displayed marking
unchanged. Indeed the conjugate of a marked torsion point has the
same real lattice coordinates, while conjugation inverts the roots
of unity in the pairing. In the rational Hodge description the
form is taken up to a factor in $\Q^\times$
\cite[Proposition~6.3]{Mil}. Thus $-\psi$ with this marking
represents precisely the image of $[\bar w,1]$ in the component of
opposite sign. The principal levels are cofinal. Since the map of
towers is injective on compatible systems and defined over $\Q$,
this proves \eqref{towerc} for $g=1$. Applying $c$ again handles
the other half-plane. Right translations commute with conjugation,
which gives the result for all $g$ and then at every finite level.
Finally $\epsilon\in B^\times\cap U$ takes the lower half-plane
to the upper one, so on $X$ we have
\begin{equation}\label{realaction}
                         c[w]=[\epsilon\bar w].
\end{equation}

\subsection{CM points}
A point $w\in\HH$ is CM if its stabiliser in $B^\times$ contains a
nonscalar. The real matrices preserving the complex line through
$(w,1)^t$ form a copy of $\C$ in $M_2(\R)$. Its intersection with
$B$ is either $\Q$ or an imaginary quadratic field, since the
centraliser of any nonscalar in that copy has dimension two. Thus
the stabiliser in the CM case is $K^\times$ for an embedded imaginary
quadratic field $K$. The optimal order is
\[
                R=K\cap\OO=\Z+f_R\OO_K ,
\]
where $f_R\ge1$ is its conductor. Its isomorphism type depends only
on $[w]$ since the normaliser acts by conjugation.

We spell out the reciprocity formula. The ring class field $H_R$ is
the abelian extension of $K$ corresponding to
$K^\times\wh R^\times\subset\wh K^\times$ by class field theory.
Here $\wh K^\times$ is the group of finite id\`eles of $K$.
We show that $[w,1]$ is defined over $H_R$. To describe its Galois action,
let $\fr a$ be an integral $\OO_K$-ideal prime to $f_RDN$, and choose
$\xi$ by
\begin{equation}\label{ideal}
     (\fr a\cap R)\OO=\xi\OO,\qquad
     \nrd(\xi)=\Nm\fr a .
\end{equation}
We claim that the arithmetic Artin symbol of $\fr a$ carries
$[w,1]$ to $[\xi^{-1}w,1]$. Identify $K$ with a subfield of $\C$
by the eigenvalue on $v_w$. For the torus
$\operatorname{Res}_{K/\Q}\mathbf G_m$ the cocharacter in the
coordinates of this embedding and its conjugate is $t\mapsto(1,t)$.
Its field of definition is $K$. The product of this cocharacter on
the first coordinate and its conjugate on the second is
$(s_1,s_2)\mapsto(s_2,s_1)$, so the reflex norm is conjugation.
With the reciprocity map of \cite[(59)--(62), Definition~12.8]{Mil},
which sends uniformisers to geometric Frobenius, a finite id\`ele
$s$ acts on $[w,1]$ by $[w,\bar s]$. In particular
$K^\times\wh R^\times$ acts trivially. Indeed $K^\times$ fixes $w$,
the subgroup is stable under conjugation, and
$\wh K^\times\cap U=\wh R^\times$. The last identity holds also
at primes dividing both conductor and level, since $x\in K_p^\times$
lies in $R_p^\times$ exactly when $x,x^{-1}\in\OO_p$. This proves
the field of definition assertion.

Choose $t$ generating $(\fr a\cap R)\wh R$, with $t_p=1$ at primes
dividing $f_RDN$. The ideal in \eqref{ideal} is locally generated
by $t_p$, so a positive-norm generator $\xi$ exists and $tU=\xi U$.
Its norm has the same valuations as $\Nm\fr a$, giving the equality
in \eqref{ideal}. Arithmetic Frobenius at a prime corresponds to the
inverse of a uniformiser in the above convention. Thus the image
under the arithmetic symbol is
\[
 [w,\bar t^{-1}]=[w,t]=[w,\xi]=[\xi^{-1}w,1].
\]
Indeed $t\bar t$ belongs to the central group
$\A_f^\times=\Q_{>0}^\times\wh\Z^\times$, which acts trivially
at this level. Compare \cite[(43.8.3)--(43.8.4)]{Voi}.

This also proves invariance of the isomorphism class of $R$ under
Galois conjugacy. At a finite prime $p$ write $\xi=t_p u_p$ with
$t_p\in K_p^\times$, $u_p\in\OO_p^\times$. Then
\[
 (\xi^{-1}K_p\xi)\cap\OO_p=u_p^{-1}R_pu_p=\xi^{-1}R_p\xi .
\]
For complex conjugation use \eqref{realaction} and the fact
that the two conjugate eigenlines have the same rational stabiliser.
By Chebotarev every element of $\Gal(H_R/K)$ can be represented
by a prime ideal away from $f_RDN$. Together with complex conjugation
these actions therefore give the whole orbit, also after passage to $X$.

\begin{lemma}\label{genus}
Suppose $r$ is prime, $r\equiv-1\pmod{8DN}$,
$r\nmid\Delta_K$ and $r\mid f_R$. For $y=[w]$ we have
\[
                     \Q(\sqrt{-r\Delta_K})\subseteq\Q(y).
\]
Consequently its closed point splits $K$ at every prime $p$ for
which $-r\in\Q_p^{\times 2}$.
\end{lemma}
\begin{proof}
Let $\sigma\in\Gal(\ol\Q/\Q)$ fix $y$ and write $\sigma=c^e\tau$
with $e\in\{0,1\}$ and $\tau$ fixing $K$. The extension
$H_R K(\sqrt{-r})/K$ is abelian. Choose by Chebotarev a prime ideal
$\fr a$ away from $2rDN f_R$ whose arithmetic Frobenius on this
extension represents $\tau$. Write $n=\Nm\fr a$ and take $\xi$ as
in \eqref{ideal}. There is a positive
normaliser $\eta$ with $\nrd(\eta)=d_0\mid DN$ such that
\[
 M=\eta\epsilon^e\xi^{-1},\qquad M(c^e w)=w,\qquad
                     \nrd(M)=(-1)^e d_0/n .
\]
Since $M$ is real as a matrix, it fixes the two eigenlines of $K$
individually for $e=0$ and exchanges them for $e=1$. Conjugation by
$M$ therefore acts on $K$ as $c^e$.

At $r$ identify $\OO_r=M_2(\Z_r)$. All three factors of $M$ are
units there. The trace-zero lattice in $R_r$ has a generator whose
image $U_0$ modulo $r$ is a nonzero nilpotent. In fact
$R_r=\Z_r+r^{v_r(f_R)}\OO_{K,r}$, so the square of a trace-zero
generator is divisible by $r$, and $R_r=K_r\cap\OO_r$ is saturated
in $\OO_r$. Division of that generator by $r$ in $\OO_r$ would
contradict primitivity in $R_r$. We have
$MU_0M^{-1}=(-1)^e U_0$. In a basis with $U_0=\mats{0}{1}{0}{0}$,
$M$ modulo $r$ is upper triangular with diagonal ratio $(-1)^e$.
Thus $d_0/n$ is a square modulo $r$.

For an odd prime $\ell\mid DN$, quadratic reciprocity gives
$(\ell/r)=(-1)^{(\ell-1)/2}(-1/\ell)=1$, where the parentheses denote
Legendre symbols. Also $(2/r)=1$. Hence $(n/r)=1$. The quadratic
character of $\Q(\sqrt{-r})$, of discriminant $-r$, at $n$ is
exactly $(n/r)$. This is the character at $\fr a$ after base change
to $K$, since Frobenius restricts to the power given by the residue
degree of $\fr a$. Thus $\tau$ fixes $\sqrt{-r}$ as well as
$\sqrt{\Delta_K}$. Complex conjugation negates both square roots,
and $\sigma$ fixes their product. This proves the inclusion. Every
completion above $p$ then contains $\sqrt{\Delta_K}$ if $-r$ is a
local square, which proves the last assertion.
\end{proof}

\subsection{The cyclic Hecke correspondence}\label{cyche}
For an integer $b\ge1$ prime to $DN$ put
\[
 C_b=\{g\in\OO:\nrd(g)=b,\quad
                      g\notin q\OO_q\text{ for every prime }q\mid b\}.
\]
The multiset $T_b^{\cyc}([w])$ consists of $[gw]$ indexed by
$\Gamma\backslash C_b$. Conjugation by a normaliser preserves
primitivity, so changing the lift merely permutes this multiset.
It is Galois equivariant, at non-CM points, as we now explain.

Take $a\in\wh B^\times$ with local elementary divisors
$(1,q^{v_q(b)})$ for $q\mid b$ and component $1$ elsewhere. Put
$U_a=U\cap aUa^{-1}$. From this level the two maps to level $U$
send $[w,v]$ to $[w,v]$ and $[w,va]$, respectively. Over a non-CM
source $[w,1]$ the geometric fibre of the first map is
\[
  (\operatorname{Stab}_{B^\times}(w)\cap U)\backslash U/U_a
           = U/U_a .
\]
Indeed the stabiliser acting on the left is $\Q^\times\cap U=\{\pm1\}$,
central and contained in $U_a$. The map $uU_a\mapsto uaU$ is a
bijection with $(UaU)/U$. Each such coset has a representative
$\xi\in C_b$ by principality and the norm sign choice, unique modulo
right multiplication by $\Gamma$. Conversely each $\xi\in C_b$
occurs, since away from $b$ it is a unit and at $q\mid b$ its
primitivity forces the stated elementary divisors. The second map
gives $[w,\xi]=[\xi^{-1}w,1]$. The involution
$\xi\mapsto\xi^*=b\xi^{-1}$ preserves $C_b$ and identifies
$C_b/\Gamma$ with $\Gamma\backslash C_b$. Projecting to $X$ gives
the asserted multiset. No ramification multiplicity enters here.
Indeed the stabilisers of $w$ and $gw$ in $B^\times$ are conjugate
by $g$, hence both consist of scalars. All effective stabilisers
on the indicated quotients are therefore trivial. As the maps are
defined over $\Q$ and the result is independent of the lift, the construction commutes with
Galois conjugation. The CM locus is Galois stable by the preceding
subsection, so all sources considered remain non-CM.

\begin{lemma}\label{rows}
At a fixed non-CM source the values of $T_b^{\cyc}$ are distinct,
and the multisets for different $b$ are disjoint. There is a
parametrisation by independent choices, for each $q^n\Vert b$, of a
row lattice $\Lambda_q\subset\Z_q^2$ with cyclic quotient of order
$q^n$. In particular the degree is
$\prod_{q^n\Vert b}q^{n-1}(q+1)$, where $q^n\Vert b$ means
$v_q(b)=n>0$.
\end{lemma}
\begin{proof}
If $[gw]=[g'w]$ for $g\in C_b$, $g'\in C_{b'}$, then
$g'g^{-1}$ is a positive normaliser, by the scalar stabiliser.
At $q\nmid DN$ the difference of the two elementary-divisor exponents
is unchanged by left multiplication by a scalar times a unit. Thus
$v_q(b)=v_q(b')$ for all such $q$, giving $b=b'$. The normaliser has
norm one, hence is a unit everywhere by the local description. Thus
$g'g^{-1}\in\Gamma$.

At $q\mid b$ choose $\OO_q=M_2(\Z_q)$. The left ideal $\OO_q g$ is
the set of matrices with rows in the row lattice of $g$. The asserted
type follows from the elementary divisors. Conversely these local
ideals, with $\OO_q$ at the other primes, give a locally principal
left ideal by intersecting the prescribed lattices with $B$. A
positive generator has norm $b$ and is unique up to $\Gamma$ on the
left. Finally a cyclic quotient is specified by a primitive pair
modulo $q^n$ up to multiplication by a unit, giving
$(q^{2n}-q^{2n-2})/(q^n-q^{n-1})$ choices.
\end{proof}

\section{From a complex isogeny to a real point}\label{surface}

\subsection{The homology representation}
Fix $\iota$ as in Theorem~\ref{main}. By the equivalence for complex
abelian varieties and polarisable rational Hodge structures of
types $(-1,0)$ and $(0,-1)$ up to isogeny, the rational endomorphisms are the
rational linear maps on $V=H_1(A_\iota(\C),\Q)$ commuting with the
complex structure on $V_\R$. Concretely, an integral multiple of any
such map preserves the period lattice, and the induced holomorphic
homomorphism of abelian varieties is algebraic. We use the standard
facts about complex tori, abelian varieties and rigidity in
\cite[Chapter~I, \S3]{Mum}, \cite[Propositions~6.1 and 7.9]{MilCM}.
In particular homomorphisms between abelian varieties over
$\ol\Q$ do not change on passage to $\C$. This also follows by
spreading a homomorphism over a connected variety over $\ol\Q$,
specialising at a closed point and using rigidity on the difference.

As a left $B$-module $V$ is isomorphic to $B$. This is immediate
by dimension for a division algebra, and in the split case both
modules are sums of two copies of the unique simple module.
Under a choice of this identification the complex structure is
right multiplication by $I\in B_\R$ with $I^2=-1$. Choose the
orientation of the real splitting so that the $i$-eigenline of $I$
is spanned by $v_z=(z,1)^t$ with $z\in\HH$, where $i=\sqrt{-1}$.
The map $b\mapsto bv_z$ identifies $B_\R$ with $\C^2$ as a complex
vector space. The stabiliser algebra of that line in $B$ is
$C=B\cap\R[I]$ and
\begin{equation}\label{endo}
               \End^0_{\C}(A_\iota)= B\otimes_{\Q} C^{\op}.
\end{equation}
Indeed $\End_\Q(B)=B\otimes_\Q B^{\op}$ by left and right
multiplication, and commutation with $I$ can be imposed on the
right coefficients in any rational basis of the left factor.
The centraliser of $I$ in $M_2(\R)$ is $\R[I]$. If $C\ne\Q$,
then $C$ is imaginary quadratic and \eqref{endo} is $M_2(C)$,
since a quadratic subfield splits a quaternion algebra. Equivalently
one may use the action on the two-dimensional right $C$-space $B$.
We treat this CM case in \S\ref{reduction}.

Suppose henceforth that $C=\Q$, so $z$ is non-CM. Composing complex
conjugation with an isogeny $A_{\bar\iota}\to A_\iota$ induces an
invertible rational map on $V$ which is antilinear on $V_\R$.
It normalises the full commutant \eqref{endo}, now left $B$. By
Skolem--Noether \cite[Main Theorem~7.7.1]{Voi} its conjugation
action on $B$ is inner. On removing the corresponding left
multiplication we get a right multiplication. Our map thus has
the form $b\mapsto u b j$ with $u,j\in B^\times$ and
\[
                           Ij=-jI .
\]
In an eigenbasis of $I$, $j$ exchanges the two eigenlines, so
$\trd(j)=0$ and $j\bar z=z$. Its norm is negative since the
fractional linear map interchanges half-planes. Rescaling by a
rational scalar, we can and do arrange
\begin{equation}\label{j}
                   j^2=m,\qquad m\ge1\text{ squarefree}.
\end{equation}

\subsection{The rectangular case}
For $m=1$, $j$ is a nonscalar involution, so $B$ is split. In a
rational splitting and a rational eigenbasis, $j$ is diagonal with
entries $1,-1$ in some order. The basis can be chosen so that the
upper half-plane is preserved. Indeed we may change the sign of one
basis vector. Under a change of coordinates by a matrix $g$, the new
line is generated by $v_{gz}$, proportional to $g v_z$, and the
algebra acts by $b\mapsto g b g^{-1}$. Thus the new period lattice
is obtained by a complex linear isomorphism, allowing for a common
scalar. In these coordinates, still denoting the parameter by $z$,
the relation $j\bar z=z$ makes $z$ purely imaginary. The period
lattice is commensurable with $M_2(\Z)v_z=(\Z z+\Z)^2$, since
both are full lattices in $Bv_z$. The elliptic curve with lattice $\Z z+\Z$
has real $j$-invariant, since its lattice is invariant under
conjugation. We call this the rectangular case.

\subsection{Two generators and an adapted order}\label{adapt}
Assume $m>1$. Identify $F=\Q(j)$ with $\Q(\sqrt m)$ by sending
$\sqrt m$ to $j$. Choose a positive squarefree integer $d$ with
$B\iso(m,-d)_{\Q}$. Then there is a $\beta\in B$ satisfying
\begin{equation}\label{beta}
                  \beta^2=-d,\qquad \beta j=-j\beta .
\end{equation}
Indeed Skolem--Noether conjugates the first generator in the given
presentation to $j$. Conversely any $\beta$ as in \eqref{beta}
gives the presentation since $B=F\oplus F\beta$.

\begin{lemma}\label{plenty}
There are infinitely many such $d$, even with the requirement that
$K_d$ split at all primes of a given finite set outside $D$.
\end{lemma}
\begin{proof}
The subspace $W_j=\{b\in B:bj=-jb\}$ is a rational plane. Indeed in
a real eigenbasis of $j$ its scalar extension consists of the
off-diagonal matrices. Thus we
can require $\nrd(b)>0$ at infinity. For $p\nmid D$ identify
$B_p=\End_{\Q_p}(F_p)$ with $j$ acting by multiplication. This is
possible since the two-dimensional representation is free of rank
one over the quadratic \'etale algebra $F_p$. If $C_p$ is its
nontrivial conjugation, we have
\[
       W_j\otimes_\Q\Q_p=F_p C_p,\qquad
                 (x C_p)^2=\Nm_{F_p/\Q_p}x .
\]
At each prescribed prime require $b$ to be so close to $C_p$ that
$b^2$ is a local square. At a further odd prime $\ell$ split in $F$
outside $2mD$ and the prescribed set, impose $v_\ell(b^2)=1$ by
approximating $(\ell,1)C_\ell$ in the split coordinates. All these
open conditions are attained by weak approximation on $W_j$. Since
$\trd(b)=0$, we have $b^2=-\nrd(b)<0$. Multiplying by a rational
scalar gives \eqref{beta} with $d$ positive and squarefree. The field
ramifies at $\ell$, which by Chebotarev can avoid the ramified
primes of any finite list of fields.
\end{proof}

Fix $d$ and $\beta$ as in \eqref{beta}, and identify
$K=\Q(\beta)$ with $K_d$. Set
\begin{equation}\label{level}
              N=\prod_{\substack{p\mid 2md\\p\nmid D}}p .
\end{equation}
We shall use an Eichler order with a rigidity property at the level
primes. For clarity we recall the lattice description
\cite[\S23.5]{Voi}. At $p\nmid D$ vertices of the Bruhat--Tits tree
are homothety classes of rank-two $\Z_p$-lattices in $\Q_p^2$.
Two vertices are adjacent if representatives are nested of index $p$.
The neighbours of a lattice $M$ correspond to lines in $M/pM$.
An edge with endpoints represented by $M,M'$ defines the order
$\End_{\Z_p}(M)\cap\End_{\Z_p}(M')$ in $B_p$. Its normaliser is
the setwise stabiliser of the edge. A unit of the order fixes both
vertices. We also need the following observation. An element in
the edge order of trace zero and norm valuation one exchanges
the endpoints. In a basis in which the lower left entry is divisible
by $p$, the element is $\mats{a}{b}{pc}{-a}$ with $p\mid a$ and
$b,c$ units, by the determinant condition. It sends $\Z_p^2$ onto
$\Z_p\oplus p\Z_p$ and its square is a scalar. An automorphism of
a tree interchanging the ends of an edge has the midpoint as its
only fixed point in the geometric realisation, by the uniqueness of
paths. In particular it stabilises no other edge.

\begin{lemma}\label{rigidorder}
There is an Eichler order $\OO$ of level $N$ containing $j,\beta$,
normalised by $j$, such that at every $p\mid N$ the defining edge
of $\OO_p$ is the unique edge stabilised setwise by both $j$ and
$\beta$. At $p\nmid DN$ the four elements $1,j,\beta,j\beta$ form
a $\Z_p$-basis of $\OO_p$.
\end{lemma}
\begin{proof}
At $p\mid D$ take the unique maximal order. Both elements are
integral there by their norms. At $p\nmid DN$ the span in the
statement is an order by \eqref{beta}. Its reduced trace pairing
$(b,b')\mapsto\trd(bb')$ has diagonal entries
$2,2m,-2d,2md$ and determinant $-16m^2d^2$, a unit at $p$.
It is maximal since the trace pairing on any overorder is integral
and the determinant changes by the square of the index. Here $j$ is
a unit.

Let $p\mid N$. In each case below, once $j$ and $\beta$ belong
to the edge order, each stabilises its edge. In fact each has trace
zero and norm valuation zero or one, so it is a unit or exchanges
the endpoints. In the realisation $B_p=\End_{\Q_p}(F_p)$ of
Lemma~\ref{plenty}, write $\beta=x C_p$. Thus
$\Nm_{F_p/\Q_p}x=-d$. Replacing the identification by multiplication
by $u\in F_p^\times$ replaces $x$ by $xu/u'$, where the prime denotes
the nontrivial automorphism of $F_p$. We may therefore choose any
$x$ of the same norm. Indeed an element $t$ of norm one is
$(1+t)/(1+t')$ unless $t=-1$, in which case use $u=j$.

Suppose first $p\mid m$, or $p=2$ and $m\equiv3\pmod4$. The algebra
$F_p$ is a ramified quadratic field with ring of integers
$\mathcal A=\Z_p[j]$. This follows from the Eisenstein equation for
$j$ in the first case and the polynomial $T^2-2T+1-m$ of $1+j$
in the second. Take the edge
of $\mathcal A$ and its maximal ideal. Conjugation preserves both
lattices and $x$ is integral by its norm, so $\beta$ belongs to the
order. The same holds for $j$. If $p\mid m$ then $j$ exchanges
the endpoints. Otherwise $j$ has unit norm and fixes exactly these
two vertices. Indeed a homothety class fixed by $j$ has a representative
preserved by $j$ itself, by the determinant valuation. It is then a
fractional $\mathcal A$-ideal, and there are exactly two such classes
up to $\Q_p^\times$. A matrix whose determinant is a unit
cannot exchange adjacent vertices, since the index of neighbouring
lattices is $p$ up to a square. This gives the required uniqueness.

Suppose next that $p\mid d$ and the first case does not apply.
Then $F_p$ is split or unramified. The unramified field is impossible
since the norm of $x$ has odd valuation. In split coordinates take
\[
        j=\operatorname{diag}(u,-u),\qquad
        \beta=\begin{pmatrix}0&1\\-d&0\end{pmatrix},\qquad
        u^2=m,\quad u\in\Z_p^\times .
\]
Use the edge of $\Z_p^2$ and $\Z_p\oplus p\Z_p$. Now $j$ fixes
both vertices and $\beta$ exchanges them.

There remains $p=2$, $m\equiv1\pmod4$ and $d$ odd. Put
$\mathcal A=\OO_F\otimes\Z_2$ and $\mathcal B=\Z_2[j]$.
Here $\mathcal A$ is split or unramified and
$\mathcal B=\Z_2+2\mathcal A$ has index two in $\mathcal A$.
Take the edge of these lattices. We may choose
$x\in1+2\mathcal A$. In the split case take $(1,-d)$.
In the unramified field case a solution of the norm equation is a
unit. Multiply it by a cube root of unity lifting the inverse of its
residue in $\F_4^\times$. This root exists by Hensel's lemma and has
norm one since conjugation inverts it. Both $j$ and $\beta$ are now
units of the edge order. On $\mathcal A/2\mathcal A$, $\beta$ acts
as the nonidentity conjugation with unique invariant line the scalars,
corresponding to $\mathcal B$. On $\mathcal B/2\mathcal B$, $j$ in
the basis $(1,j)$ acts by $\mats{0}{1}{1}{0}$, also with a unique
invariant line, necessarily the one corresponding to $\mathcal A$.
Neither endpoint can have a further common fixed neighbour.
Since a tree automorphism fixing two vertices fixes their whole
path, there is no other common fixed vertex, and neither element
can exchange endpoints. This proves uniqueness at two.

Finally the local prescriptions agree almost everywhere with the
completion of the order $\Z+\Z j+\Z\beta+\Z j\beta$. Their
intersection in $B$ is a global order with precisely those
completions \cite[Theorem~9.4.9 and Lemma~9.5.3]{Voi}. The element $j$ normalises
it because it normalises every completion.
\end{proof}

Take $\OO$ as in Lemma~\ref{rigidorder} and use the curve $X$ of
\S\ref{curves} at the level \eqref{level} for this order. Since $j\epsilon^{-1}$ is a positive
normaliser, \eqref{realaction} gives
\[
                          x=[z]\in X(\R).
\]

\subsection{Algebraicity and isogeny classes}\label{moduli}
Use the data of \S\ref{tower} for the chosen order. Write
$\mathcal A_e$ for the coarse moduli variety over $\Q$ of principally
polarised abelian varieties of dimension $e=\frac12\dim_\Q V_0$.
The Siegel level is
\[
          K_0=\operatorname{Stab}_{\operatorname{GSp}(V_0,\psi)(\A_f)}
                       (\wh\Lambda),
\]
where $\operatorname{GSp}$ denotes the group of symplectic similitudes.
Since $\rho(U)\subseteq K_0$, the map of towers induces a morphism
over $\Q$ from the noncuspidal locus of $X_\OO$ to $\mathcal A_e$
\cite[\S6]{Mil}, \cite[\S\S1.8.1, 2.5 and 2.11(a)]{Moo}.
At $[w,1]$ with $w\in\HH$ this morphism gives the polarised
torus with complex structure $J_w$ on $\Lambda\otimes\R$.
It has finite fibres. Indeed $J_w$ determines $w$ by faithfulness
of $\rho$, whereas a fixed polarised torus has only countably many
markings by $\Lambda$. Thus the algebraic map is nonconstant and
its source is an integral curve.

For $D>1$ we obtain the morphism $X_\OO\to\mathcal A_2$ with
surface $\C^2/\OO_0 v_w$. For $D=1$ we obtain a map to the
$j$-line, extending to a finite map $X_\OO\to\mathbf P^1_j$.
Indeed the row $(1,-w)P$ is proportional to $(1,-P^{-1}w)$, where
$P^{-1}w$ denotes the fractional linear action. Thus the elliptic
lattice is homothetic to $\Z+\Z(P^{-1}w)$. Taking the square again
gives the surface $\C^2/\OO_0 v_w$ up to isomorphism, because
$P^{-1}v_w$ is proportional to $v_{P^{-1}w}$ and
$P^{-1}\OO_0=M_2(\Z)P^{-1}$.
In either case the geometric isogeny class of the surface attached
to a noncuspidal point of $X$ is independent of the lift to $X_\OO$.
For $a\in B^\times$ of positive norm, $v_{aw}$ is a nonzero complex
multiple of $a v_w$, and $\OO_0 a$ and $\OO_0$ are commensurable.
This also shows that Hecke neighbours give the same class.

For $w=z$ the lattice $\OO_0 v_z$ is commensurable with the period
lattice of $A_\iota$. The resulting surface has a model over $\ol\Q$,
being a quotient of $A_\iota$ by a finite subgroup, all of whose
points are algebraic. The polarisation descends by rigidity applied
to the map to the dual. To see that the descended map is a polarisation,
spread out an ample line bundle inducing it over a finite type
$\ol\Q$-algebra in $\C$. After shrinking the base we may retain both
ampleness and the identity of the induced homomorphism with the
given one. Specialising at a closed point now supplies the required
line bundle over $\ol\Q$. In the split case
the elliptic factor descends by the corresponding projector.
Our point thus has algebraic image in the appropriate moduli space.
Since the fibres are finite, $[z,1]$ and hence $x$ are algebraic.
On the noncuspidal locus of $X_\OO$ both the map to $X$ and
the map to the moduli space are defined over $\Q$. Applying a Galois
automorphism to any lift now
shows that the class attached to a conjugate of $x$ is the conjugate
isogeny class. This argument requires no descent of a particular
object to its coarse moduli field.

The same descent applies in the rectangular case. An elliptic
factor of the algebraic square is defined over $\ol\Q$ by the
corresponding projector. Its real algebraic $j$-invariant gives an
elliptic model over a number field with a real embedding, for example
over the field generated by that invariant.

\subsection{The real conjugates}
List the distinct real conjugates of $x$ as $x_1=x,\ldots,x_h$.
Choose lifts $z_i\in\HH$ with $z_1=z$. All are non-CM by
\eqref{endo} and the preceding isogeny description. By
\eqref{realaction}, there is a negative-norm normaliser $j_i$ with
$j_i\bar z_i=z_i$. Any two choices differ by a rational scalar,
since their quotient fixes the non-CM point $z_i$. On clearing
denominators and taking imaginary parts in $j_i\bar z_i=z_i$
one obtains $\trd(j_i)=0$. Scale it as in
\S\ref{curves} so that
\[
              j_i\in\OO,\qquad j_i^2=m_i,\quad
               m_i\mid DN,\qquad j_1=j,\quad m_1=m .
\]
If any $m_i=1$, we are in the rectangular case for a conjugate of
$A$. Otherwise each $m_i>1$, a condition automatic for a division
algebra. In the remainder of this subsection assume this last case.

The set $G_i=\{w\in\HH:j_i\bar w=w\}$ is a geodesic for the metric
$|dw|/\operatorname{Im}w$. It has the parametrisation
\begin{equation}\label{paths}
 w_i(t)=\exp\left(\frac{t j_i}{2\sqrt{m_i}}\right)z_i,\qquad
            P_i(t)=[w_i(t)]\in X(\R),\qquad t\in\R .
\end{equation}
Indeed in oriented real coordinates with
$j_i=\operatorname{diag}(\sqrt{m_i},-\sqrt{m_i})$ the geodesic is the
imaginary axis and the motion is multiplication by $e^t$.
In particular $w_i$ has speed one. The maps $P_i$ are nonconstant
real analytic maps. Write
\[
                    I_m=\{i:1\le i\le h,\ m_i=m\}.
\]
Choose a totally positive unit $\varepsilon>1$ of norm one in
$\Z[\sqrt m]$, where the indicated embedding takes $\sqrt m>0$.
Such a unit exists by the unit theorem, on taking a power congruent
to one modulo the conductor. As in the local calculation, a prime denotes quadratic
conjugation. For $i\in I_m$ substitute $j_i$ for
$\sqrt m$. The image of $\varepsilon$ lies in $\Gamma$, so all
these $P_i$ have the common positive period
\begin{equation}\label{period}
                         L_0=\log(\varepsilon/\varepsilon').
\end{equation}

\section{Reduction of the two types of points}\label{reduction}

For an abelian variety $U$ over an algebraically closed field $k$ of
characteristic $p$, its $p$-rank is
$s(U)=\dim_{\F_p}U[p](k)$. Its rational \'etale Tate module
$(\varprojlim_n U[p^n](k))\otimes_{\Z_p}\Q_p$, with transition maps
multiplication by $p$, has dimension $s(U)\le\dim U$.
We shall first detect $p$-rank zero. This property is invariant
under isogenies, since an isogeny has an inverse after tensoring
homomorphisms with $\Q$. At places of good reduction the same
argument applies to specialisations of isogenies of any degree.
Indeed homomorphisms extend over the valuation ring by the N\'eron
mapping property \cite[\S\S1.2, 1.4]{BLR}, after taking a field
where they are defined, and the compositions with a quasi-inverse
after clearing denominators remain multiplication maps. For the
good reduction criterion see \cite[Theorem~1]{ST}.

\begin{lemma}\label{rank}
Outside a finite set of rational primes depending on $A$ and its
QM action, a good reduction of $A$ with $p$-rank zero is superspecial.
\end{lemma}
\begin{proof}
The order $B\cap\End_{\ol L}(A)$ has completion $M_2(\Z_p)$ away
from finitely many primes. Choose a finite extension defining a basis
of the order and specialise the action. On the covariant Dieudonn\'e
module $\mathcal M$ of the special fibre over $k=\ol{\F}_p$ there is
then a unital action of $M_2(\Z_p)$ commuting with the Dieudonn\'e
operators $\mathcal F$ and $\mathcal V$, semilinear for Witt
Frobenius and its inverse, respectively. Recall that $\mathcal M$
is free over the ring $W(k)$ of Witt vectors, that
$\mathcal F\mathcal V=\mathcal V\mathcal F=p$, and that
$\mathcal M/\mathcal V\mathcal M$ is the Lie algebra of the fibre.
For these conventions and the formula for the $a$-number below see
\cite[Theorem~4.33 and Proposition~4.35]{CO}, \cite[\S2]{TXY}.

The vanishing of the $p$-rank says that the $p$-torsion is connected.
So is its Cartier dual, since the dual abelian variety is isogenous
to the original one. A sufficiently high iterate of relative Frobenius kills a finite
connected group scheme over $k$, since the augmentation ideal of
its coordinate ring is nilpotent. Applying this to both groups and
using Cartier duality shows that both Frobenius and Verschiebung
are nilpotent on the $p$-torsion. Its covariant module is
$\mathcal M/p\mathcal M$, on which the two maps correspond
respectively to $\mathcal V$ and $\mathcal F$, with the usual
Frobenius twists \cite[Proposition~4.53(ii) and \S4.54]{CO}. Thus
both operators are nilpotent modulo $p$. Every sufficiently long word in the
two operators is then zero modulo $p$, since each mixed word
contains a factor $\mathcal F\mathcal V$ or $\mathcal V\mathcal F$.
It follows that
\[
       0< a=\dim_k\bigl(\mathcal M/(\mathcal F\mathcal M+
                 \mathcal V\mathcal M)\bigr)\le 2 .
\]
Here $a$ is the $a$-number, equivalently the dimension of
$\operatorname{Hom}_k(\alpha_p,A_v\otimes k)$ at the place $v$,
where $\alpha_p$ is the kernel of Frobenius on the additive group
over $k$. For the upper bound use the Lie algebra description. For the
strict inequality observe that if the quotient vanished, iteration
would express the whole nonzero module modulo $p$ as a sum of images of arbitrarily long
words. The diagonal matrix units split the quotient into two summands,
and the off-diagonal units give mutually inverse $k$-linear maps
between them. Hence $a=2$. By the superspeciality criterion of Oort
\cite[Theorem~2 and Remark~3]{Oor}, in the form of
\cite[Theorem~2.3]{TXY}, this proves the lemma.
\end{proof}

\begin{lemma}\label{cmrank}
If an abelian surface over a number field with a unital action
of $M_2(K)$ up to isogeny has good reduction in residue characteristic
$p$ inert in the imaginary quadratic field $K$, the reduction has
$p$-rank zero. The analogous conclusion holds for an elliptic curve
over a number field with an action of $K$ up to isogeny.
\end{lemma}
\begin{proof}
After a finite extension all actions can be specialised by extending
integral multiples and then tensoring with $\Q$. Positive $p$-rank
$s$ would give, after scalar extension to $\Q_p$, a unital map
$M_2(K_p)\to M_s(\Q_p)$ on the rational \'etale
Tate module. Since the source is simple of dimension eight over
$\Q_p$ and $s\le2$, this is impossible. For an elliptic curve use
$K_p\to\Q_p$ instead.
\end{proof}

In the CM case of \eqref{endo}, Chebotarev gives infinitely many
rational primes inert in $C$. Lemmas~\ref{cmrank} and \ref{rank}
settle Theorem~\ref{main} in this case. In the rectangular case
of \S\ref{surface}, Elkies's theorem \cite{Elk89} applies to the
elliptic model there. The square has $p$-rank zero at the resulting
places. Taking conjugates, making a finite extension or passing across
a fixed geometric isogeny preserves the set of rational primes with
some good reduction of $p$-rank zero up to a finite set. In fact one
can pass to a common finite Galois extension, discard the bad primes
of the finitely many varieties, and use invariance under residue field
extension and isogeny. Thus Lemma~\ref{rank} completes this case too.
We now work with $x$ non-CM and every $m_i>1$.

\begin{lemma}\label{separate}
There is a finite set $S_0$ of rational primes and a smooth proper
model of $X$ with geometrically integral fibres away from $S_0$ with
the following property. Suppose $p\notin S_0$ is inert in an imaginary
quadratic field $K$. If a Hecke neighbour of a conjugate of $x$ and
a CM point of field $K$ have the same geometric reduction on $X$,
then $p\in\Sigma(A)$. For fixed $A$, action and curve, $S_0$ is
independent of the CM field, conductor and Hecke degree. In particular
$p$ may divide the conductor or the Hecke degree.
\end{lemma}
\begin{proof}
First suppose $D>1$. On a finite cover of $X$ one can work with
an abelian scheme, including over the points with extra automorphisms
downstairs. Here are the construction and the required uniformity.
Use the map $X_\OO\to\mathcal A_2$ of \S\ref{moduli}. Take the
fine moduli scheme of principally polarised surfaces with a full
level-$3$ structure, a basis of the $3$-torsion symplectic up to
a multiplier for the Weil pairing. It carries a universal abelian
scheme \cite[Notations, p.~4, and \S1.8.1]{Moo}. Forgetting the
level is finite and surjective onto $\mathcal A_2$. Indeed, allowing
all pairing multipliers, this is the quotient by the finite group
of level changes \cite[Remark~5.29(c) and \S6]{Mil}. Every geometric
object admits such a basis. We use this only in characteristic zero.

Work over $\ol\Q$. Pull the fine moduli scheme back to $X_\OO$
and normalise a reduced component dominating $X_\OO$. Take a
Galois closure of its function field over $\ol\Q(X)$ and normalise
$X_{\ol\Q}$ in this extension. The result is a smooth projective
curve $\widetilde X$ with finite map $\pi:\widetilde X\to X_{\ol\Q}$,
deck group $G$ and abelian scheme obtained by pullback from the
fine moduli scheme. The intermediate maps exist by normality.
All data, including the group action on the curve, are defined
over a single number field. We require no action on the abelian scheme.

Choose a smooth projective model $\mathcal X$ of $X$ with
geometrically integral fibres over a localisation of $\Z$. Write
$R_0$ for the ring of integers of the chosen number field with
finitely many primes inverted, enlarging the inverted set as needed.
Over $R_0$ spread out the covering to a finite map
$\widetilde{\mathcal X}\to\mathcal X_{R_0}$, the group action over
$\mathcal X_{R_0}$ and the abelian scheme over $\widetilde{\mathcal X}$.
More explicitly, extend the data of finite presentation and identities,
retaining projectivity of the curves, finiteness of the map and
properness of the group scheme. After shrinking to the flat locus,
smoothness and geometric integrality of the fibres hold on open
sets containing the generic data. The closed failure loci on the
proper curves map to closed subsets of the number ring missing
the generic point, so only finitely many primes need be removed.
See \cite[(8.8.2), (8.10.5), (11.3.1) and (12.2.4)]{EGA}.

Over $\ol\Q$ the group $G$ acts transitively on the geometric points
of each fibre of $\pi$, even at branch points, by transitivity on
extensions of a valuation in a Galois extension. This persists for our comparison
after further localisation. In fact consider the complement of the
union of the graphs of the elements of $G$ in
\[
      \widetilde{\mathcal X}\times_{\mathcal X_{R_0}}
                  \widetilde{\mathcal X}.
\]
Its generic fibre over $R_0$ is empty, as can be tested over $\ol\Q$.
The complement is quasi-compact by noetherianity. A finite cover of
it by affine schemes $\operatorname{Spec}C_i$ therefore suffices.
For each $i$ we have $C_i\otimes_{R_0}\operatorname{Frac}(R_0)=0$,
so some nonzero element of $R_0$ kills $1$ in $C_i$. Inverting
the product of these elements removes the entire complement. Include in $S_0$ all rational primes below
omitted primes. Fix the embedding into $\ol{\Q}_p$ used for reduction
and use its restriction to the same number field for both lifts.
Properness gives reductions of arbitrary lifts over a common finite
extension. If the two points meet downstairs, a translate of the first
lift therefore meets the second upstairs.

At these two lifts the geometric special fibres of the abelian scheme
are isomorphic. By \S\ref{moduli} one generic fibre is isogenous to a
conjugate of $A$, independently of the translate chosen. The other has
endomorphism algebra $M_2(K)$ by \eqref{endo}, applied to its period
lattice, so its special fibre has $p$-rank zero by Lemma~\ref{cmrank}.
Include in $S_0$ also the rational primes below bad places of $A$
and its conjugates and the exceptions of Lemma~\ref{rank}. After
a further finite local extension we may specialise the isogeny, so
the conjugate of $A$ has reduction of $p$-rank zero. Restricting the
place along the corresponding embedding of $L$ gives a good place
of $A$ with the same geometric $p$-rank. Lemma~\ref{rank} applied
to $A$ gives $p\in\Sigma(A)$. Only $p$-rank has been transported
across the isogeny, and no model of the varying correspondence was
needed.

When $D=1$, take the Galois closure of $X_\OO\to X$ over $\ol\Q$
and spread out
the composite morphism from the covering curve through
$X_\OO$ to $\mathbf P^1_j$ of \S\ref{moduli} along with the cover and deck action, again
including the excluded primes in $S_0$. The graph argument gives
coincident reductions of two $j$-values. The first elliptic curve
has potentially good reduction,
since its square is isogenous to a conjugate of $A$ with good reduction.
Indeed, after the isogeny is defined, for any prime $\ell\ne p$
its rational $\ell$-adic Tate module (the inverse limit of the
geometric $\ell^n$-torsion tensored with $\Q_\ell$) is a summand
of an unramified representation. The good reduction criterion
\cite[Theorem~1]{ST} applies. The CM elliptic curve also has
potentially good reduction \cite[Proposition~7.12]{MilCM}. Indeed,
otherwise
it would acquire multiplicative reduction after a finite extension
\cite[Chapter~VII, \S5]{Sil}. Defining its endomorphisms there and
restricting their N\'eron extensions to the geometric identity torus
would give a unital map $K\to\End^0(\mathbf G_m)=\Q$, which is
impossible. Thus the two reduced $j$-invariants are finite and equal.
The curves are geometrically isomorphic in reduction, and
Lemma~\ref{cmrank} gives the conclusion as above.
\end{proof}

\section{Separating the real branches}\label{isolation}

For $i\in I_m$ and $\delta\in\{1,-1\}$ let
$h_{i,\delta}\in\PGL_2^+(\R)$ be the unique orientation-preserving
isometry with
\begin{equation}\label{h}
       h_{i,\delta}w_1(t)=w_i(\delta t)\quad(t\in\R).
\end{equation}
Here $\PGL_2^+(\R)$ is the group of positive-determinant real
matrices modulo scalars. In the respective diagonal coordinates of
\S\ref{surface} the required maps are $w\mapsto a w$ for $\delta=1$
and $w\mapsto-a/w$ for $\delta=-1$, where $a>0$ is fixed by the
condition at $t=0$. These maps are unique, since a fractional
linear transformation is determined by three values. In particular
$h_{i,\delta} j h_{i,\delta}^{-1}=\delta j_i$.
Call such an isometry rational if represented by an element of
$B^\times$.

Let $\T_d$ be the union of the primes dividing $2mdD$ and the primes at
which some rational $h_{i,\delta}$ fails to normalise $\OO_p$.
Multiplying a representative by a rational scalar does not affect
this condition. There are only finitely many such isometries and
each chosen representative is a unit almost everywhere. Thus
$\T_d$ is finite and is fixed once $d$, the order, the lifts and
the orientations have been chosen. In particular it precedes
$\mathcal R$, $S$ and the auxiliary prime $s$ below.

\subsection{Varying the conductor}
For Theorem~\ref{main} alone one can take any $d$ from
Lemma~\ref{plenty} and $\mathcal R=\varnothing$.
For Theorem~\ref{inert} take the prescribed $d$ and any
$\mathcal R$ as in its statement. A prime $p$ will be called
suitable if it is inert in $K=K_d$ and in $\Q(\sqrt{-r})$
for each $r\in\mathcal R$. For odd $p\ne r$ the latter condition
is precisely $(p/r)=-1$ by reciprocity, since $r\equiv3\pmod4$.

Suppose that only finitely many suitable primes belong to $\Sigma(A)$.
Let $S$ be a finite set containing those primes, $S_0$ of
Lemma~\ref{separate}, $\T_d$, $\mathcal R$ and all primes dividing $2DN\Delta_K$.
Choose a prime $s$ by Dirichlet's theorem with
\begin{equation}\label{schoice}
                  s\equiv-1\pmod{8DN\prod_{p\in S}p}.
\end{equation}
Thus $s\notin S$ and $-s$ is a square in every $\Q_p$ with $p\in S$.
Every prime $\ell\in\mathcal R\cup\{s\}$ is $-1$ modulo $8DN$ as
$N\mid 2md$. It splits in $F$, since each prime factor of $m$ is a
square modulo $\ell$ by reciprocity.

We record a fact about the order $\Z[j]$ used here and again in
\S\ref{contradiction}. For an odd split prime $\ell\nmid m$, fix
one prime $\mathfrak l$ above it in this order. There is a totally
positive $\alpha_\ell\in\Z[j]$ generating $\mathfrak l^{e_\ell}$ for
some $e_\ell>0$. Indeed a power of the extended prime in $\OO_F$
is principal. A generator is a unit modulo the conductor of $\Z[j]$
when the conductor exceeds one. Thus a further power is congruent
to one modulo the conductor, and
squaring makes it totally positive. The ideal equality in $\Z[j]$
follows locally, using equality of the orders away from the conductor
and the unit condition at the conductor. In particular
$\Nm_{F/\Q}\alpha_\ell=\ell^{e_\ell}$.

For $k\ge1$ form
\begin{equation}\label{bk}
 \begin{split}
 \lambda_k&=\alpha_s^k\prod_{r\in\mathcal R}\alpha_r,\qquad
 n_k=\Nm_{F/\Q}\lambda_k,\\
 \beta_k&=n_k\lambda_k\beta\lambda_k^{-1}
                  =\lambda_k^2\beta,\qquad
 a_k=\nrd(\beta_k)=n_k^2d .
 \end{split}
\end{equation}
The equality for $\beta_k$ uses $\beta x=x'\beta$ for $x\in F$.
Write $K^{(k)}=\lambda_k K\lambda_k^{-1}$, identified with $K$.
The fixed point of $\beta$ in $\HH$ is on $G_1$. Indeed in the
diagonal coordinates for $j$ the matrix of $\beta$ is off-diagonal
with positive determinant, so its fixed point in the upper half-plane
is imaginary. The totally positive element $\lambda_k$ translates
this geodesic. Denote the fixed point of $\beta_k$ by $w_1(t_k)$
and the closed point of $P_1(t_k)$ by $Y_k$.

\begin{lemma}\label{many}
The points $Y_k$ are distinct. Each splits $K$ at all primes in $S$.
For $p\notin S$ inert in $K$ but not suitable, every $Y_k$ also splits
$K$ at $p$. After deletion of finitely many indices, the map
$\HH\to X(\C)$ is unramified at every $w_1(t_k)$.
\end{lemma}
\begin{proof}
The element $\beta_k$ is integral by \eqref{bk} and primitive in
$\OO$. Indeed $\beta$ is primitive by its squarefree norm. At
primes away from $n_k$ the element $\beta_k$ is a unit scalar times the
conjugate of $\beta$ by an order unit. For $\ell\mid n_k$, take an integral eigenbasis
of $j$ in the maximal split order $\OO_\ell=M_2(\Z_\ell)$. This
exists since the eigenvalues are distinct modulo $\ell$, so that
the two eigenprojectors are integral. Both off-diagonal entries of $\beta$ are
units since $\ell\nmid d$. The two coordinates of $\lambda_k$ have
valuations $0,v_\ell(n_k)$ in some order. Thus left multiplication
by $\lambda_k^2$ leaves one unit entry.

Consequently $\beta_k$ generates the trace-zero lattice of the
optimal order $R_k=K^{(k)}\cap\OO$. Put $R_* = K\cap\OO$. We claim
\begin{equation}\label{exactcond}
                f_{R_k}=n_k f_{R_*},\qquad f_{R_*}\mid 2 .
\end{equation}
Indeed $R_*$ contains $\Z[\beta]$, which has index one or two in
$\OO_K$ since $d$ is squarefree. For $p\nmid n_k$ the element
$\lambda_k$ belongs to $\OO_p^\times$ and conjugates $(R_*)_p$
onto $(R_k)_p$. This accounts in particular for the prime $2$.
Every prime $\ell\mid n_k$ is odd and unramified in $K$. The maximal
quadratic order locally has a trace-zero generator with unit square,
and the trace-zero lattice of an order of conductor exponent $u$
is $\ell^u$ times that of the maximal order, by taking trace-zero
parts in $\Z_\ell+\ell^u\OO_{K,\ell}$. Comparing with
$\beta_k^2=-n_k^2d$ gives $u=v_\ell(n_k)$, proving
\eqref{exactcond}. The exponent at
$s$ is $ke_s$, so Galois invariance of the optimal order gives
distinct closed points. Lemma~\ref{genus} at $s$ proves the assertion at
$S$. If $p\notin S$ is inert in $K$ but not suitable, it splits
in some $\Q(\sqrt{-r})$ with $r\in\mathcal R$. Since $r$ divides
the conductor, the same lemma at $r$ proves the assertion at $p$.
Finally the quotient has only finitely many elliptic points,
the images of points in $\HH$ with nontrivial stabiliser in $\Gamma^*$.
Indeed the kernel of reduction of $\Gamma$ modulo an odd prime
has finite index and is torsion free. The latter follows by applying
the $p$-adic logarithm on $1+p M_4(\Z_p)$ to the left regular
representation at that prime $p$. Its image in $\Gamma^*$ thus
gives a finite cover ramified at every elliptic point, and the map
of compactified curves has only finitely many branch values. Delete all closed points
meeting these values.
\end{proof}

\subsection{Isolation}
We write $P\in Y$ when $P$ is one of the geometric points over the
closed point $Y$. All indices below are among those retained in
Lemma~\ref{many}.

\begin{proposition}\label{isolate}
For $i\in I_m$ and $\delta=\pm1$ we have
\[
              P_i(\delta t_k)\in Y_l
          \quad\Longrightarrow\quad i=1,\quad \delta=1,\quad k=l.
\]
\end{proposition}
\begin{proof}
Set $h=h_{i,\delta}$ and suppose the incidence holds. At the lift
$w_i(\delta t_k)$ take a generator $\beta_*$ of the trace-zero
lattice of the optimal CM order. This order is isomorphic to $R_l$
by \S\ref{curves}. In particular $(\beta_*)^2=-a_l$, and $\beta_*$
is primitive in $\OO$ by optimality. The trace-zero real matrices
preserving the eigenline of an interior point form a real line.
By \eqref{h} and the norms we therefore have
\begin{equation}\label{generators}
        h j h^{-1}=\delta j_i,\qquad
        h\beta_k h^{-1}=\pm(n_k/n_l)\beta_* .
\end{equation}
Since $1,j,\beta_k,j\beta_k$ form a rational basis of $B$, these
identities show that conjugation by $h$ preserves $B$. By
Skolem--Noether it agrees there with conjugation by some element
of $B^\times$. The centraliser of $B$ in $M_2(\R)$ consists of
scalars because $B$ spans that matrix algebra over $\R$. Thus $h$
is rational in the sense of \eqref{h}.

Now $s\notin\T_d$, so $h$ normalises $\OO_s$. Both
$h\beta_k h^{-1}$ and $\beta_*$ belong to
$\OO_s\setminus s\OO_s$. Hence $v_s(n_k/n_l)=0$ by
\eqref{generators}. Since $n_k/n_l=s^{e_s(k-l)}$, we must have $k=l$.
We claim that $h$ normalises the global order. It remains to
check the primes in $\T_d$. At division primes normalisation is
automatic. For every $p\in\T_d$ we have $p\nmid n_k$ by the choice
of $\mathcal R$ and $s$. Thus $\lambda_k\in\OO_p^\times$, since its inverse is
$\lambda_k'/n_k$, and
\eqref{bk} expresses $\beta_k$ as a unit scalar times a conjugate
of $\beta$ by a unit commuting with $j$.

If $p\nmid DN$, Lemma~\ref{rigidorder} shows that
$1,j,\beta_k,j\beta_k$ span $\OO_p$. Their images are integral by
\eqref{generators}. Conjugation preserves the trace pairing, so the
inclusion $h\OO_p h^{-1}\subseteq\OO_p$ has index one.
If $p\mid N$, let $E_p$ be the edge of $\OO_p$.
It is still the unique edge stabilised by both $j$ and $\beta_k$,
by the preceding unit conjugation. The two images in
\eqref{generators} belong to the edge order, have trace zero and
have norm valuations zero or one, since $p\nmid n_k$ and $m,d$
are squarefree. Each therefore stabilises $E_p$ by the observation
before Lemma~\ref{rigidorder}. Pulling the edge back by $h$ shows
$h^{-1}E_p=E_p$, as required.

It follows that $h\in\Gamma^*$. Evaluating \eqref{h} at $0$ now
gives $x_i=x_1$, hence $i=1$. The projective rational stabiliser of
$z_1$ is trivial because $z_1$ is non-CM. Thus $h$ is the identity
and $\delta=1$.
\end{proof}

Apply Lemma~\ref{norm} to the $Y_k$ with the set $S$ above, obtaining
$f\in\Q(X)^\times$. At real points define the sign of $f$ wherever
$f$ is finite and nonzero, extending by continuity at zeros and poles
of even order. The order of a meromorphic function in a real local
parameter shows that this extension is well defined and that at an
odd order the sign changes. Put
\begin{equation}\label{signfunction}
                    H(t)=\prod_{i\in I_m}\sgn f(P_i(t)).
\end{equation}
It is locally constant away from finitely many points of the circle
$\R/L_0\Z$, since the maps $P_i$ are nonconstant and real analytic.
Choose any $Y_k\in\mathcal D(f)$. At $t_k$ exactly the first factor
changes sign by Proposition~\ref{isolate}. The change really occurs,
because the quotient is unramified there and $w_1$ has nonzero speed.
At $-t_k$ every factor is continuous by the same proposition.
In particular $H(t)H(-t)$ takes both signs on open intervals.

\section{Real Hecke fibres and the sign contradiction}\label{contradiction}

We first identify the real points in a cyclic Hecke fibre of
$x_i$. For $b$ prime to $2DN$ complex conjugation acts on the
indexing classes of \S\ref{cyche} by
\begin{equation}\label{conjhecke}
                            g\longmapsto j_i g j_i^{-1}.
\end{equation}
Indeed $\bar z_i=j_i^{-1}z_i$ and $j_i\epsilon^{-1}$ is a positive
normaliser, so
$[\epsilon g\bar z_i]=[j_i g j_i^{-1}z_i]$. Conjugation by $j_i$
preserves $\OO$ and $\Gamma$. Distinctness in Lemma~\ref{rows}
shows that being real means precisely that the class is fixed.

\begin{lemma}\label{realhecke}
For each $q^n\Vert b$ the number of fixed local choices for $x_i$
is zero if $q$ is inert in $\Q(\sqrt{m_i})$ and two if it splits.
\end{lemma}
\begin{proof}
Since $j_i\in\OO_q^\times$, \eqref{conjhecke} acts on row lattices
by right multiplication by $j_i^{-1}$. A lattice of the required
cyclic type has one-dimensional image modulo $q$. An inert prime
permits no invariant line. At a split prime the two eigenvalues
of $j_i$ are distinct modulo $q$, because $q\nmid2DN$ and
$m_i\mid DN$. The two integral eigenprojectors therefore preserve
a stable lattice. In an eigenbasis the exponents of the two
rank-one summands must be $(n,0)$ or $(0,n)$ since the quotient
is cyclic. Both choices work.
\end{proof}

Choose distinct odd primes $q_1,\ldots,q_u$ outside $DN$, all split
in $F$, so that for each $m_i\ne m$ at least one $q_\nu$ is inert in
$\Q(\sqrt{m_i})$. For each distinct field this follows from Chebotarev
in its biquadratic compositum with $F$. If there are no other fields,
choose one split prime, so $u\ge1$. As in \S\ref{isolation}, take
$\rho_\nu\in\Z[\sqrt m]$ totally positive generating a power of one
of the primes over $q_\nu$, say of exponent $a_\nu>0$. Define
\[
 \theta_\nu=\log(\rho_\nu/\rho_\nu'),\qquad
         b=\prod_{\nu=1}^u q_\nu^{a_\nu l_\nu},
                        \qquad l_\nu\in\Z_{\ge1}.
\]
At $i\in I_m$ use the embedding $\sqrt m\mapsto j_i$.
The products obtained by choosing, independently for each $\nu$,
$\rho_\nu^{l_\nu}$ or $(\rho_\nu')^{l_\nu}$ give exactly the fixed
classes. Indeed these matrices are in $\OO$, have the required norms
and are units away from $b$. In the integral eigenbasis at $q_\nu$
the two diagonal entries have valuations $0,a_\nu l_\nu$ in
either order. The corresponding rows generate exactly the two
lattices of Lemma~\ref{realhecke}, in the dual basis. The parametrisation \eqref{paths} now
gives the real values
\begin{equation}\label{shifts}
       P_i\left(\sum_{\nu=1}^u\delta_\nu l_\nu\theta_\nu\right),
                    \qquad \delta\in\{1,-1\}^u .
\end{equation}
Here the logarithm is the logarithm of the ratio of the positive
diagonal entries. Thus the shifts are the same for every $i\in I_m$.
At all other real sources there is no real value by Lemma~\ref{realhecke}.

Let $Z_b$ be the multiset union of $T_b^{\cyc}(x')$ over \emph{all}
distinct geometric conjugates $x'$ of $x$, retaining multiplicities
between different sources. It is Galois stable by \S\ref{cyche} and
has even cardinality by Lemma~\ref{rows}. For all but finitely many
$b$ it avoids the divisor of $f$, since the values for different
$b$ at a fixed source are disjoint. At each inert $p\notin S$ of $K$
there are two possibilities. If $p$ is suitable, it does not belong
to $\Sigma(A)$ by our assumption and the choice of $S$.
Lemma~\ref{separate} gives disjoint reduction from $\mathcal D(f)$.
Otherwise every point of $\mathcal D(f)$ splits $K$ at $p$ by
Lemma~\ref{many}. Hence Lemma~\ref{positive} gives
\[
                           \prod_{y\in Z_b} f(y)>0 .
\]
Conjugate nonreal sources contribute positive products in pairs,
even if some values are real. At each real source the nonreal values
also pair. Equations \eqref{signfunction} and \eqref{shifts} give
\begin{equation}\label{constraint}
        \prod_{\delta\in\{1,-1\}^u}
         H\left(\sum_{\nu=1}^u\delta_\nu l_\nu\theta_\nu\right)=1 .
\end{equation}

Each $\theta_\nu/L_0$ is irrational. A rational relation would make
a nonzero power of $\rho_\nu/\rho_\nu'$ a unit by \eqref{period},
contrary to its valuation at the chosen prime above $q_\nu$.
Thus the tuples $(l_\nu\theta_\nu)_\nu$ are dense in
$(\R/L_0\Z)^u$, even with each $l_\nu$ arbitrarily large. Indeed
an irrational rotation has dense positive orbit since the only
proper closed subgroups of a circle are finite and positive iterates
return arbitrarily close to zero by the pigeonhole principle.
The $l_\nu$ vary independently. Unique factorisation makes the
map from the tuple of exponents to $b$ injective, so deleting
the finitely many excluded $b$ leaves a dense set.

On this torus consider the product
$\prod_{\delta}H(\sum_\nu\delta_\nu t_\nu)$ near
$\sum_\nu t_\nu=t_k$ for the index chosen after
\eqref{signfunction}. The all-positive factor changes sign and the
all-negative one is continuous. When $u>1$, every other signed sum
is nonconstant on this translate of a subtorus. In fact varying two
coordinates of opposite signs by opposite amounts varies that sum
by twice the amount. The inverse images of the finitely many
exceptional parameters of $H$ under these remaining sums have empty
interior there and are closed. Choose a point avoiding their finite
union. For $u=1$ no avoidance is needed. Crossing the indicated
translate transversely at the chosen point changes the sign of the
product. Thus the product is negative on some nonempty open set.
Density contradicts \eqref{constraint}.

This proves that infinitely many suitable primes belong to
$\Sigma(A)$. In the division case with $\End^0_{\ol L}(A)=B$ the
integer $m$ was fixed by \eqref{j} before any choice of $d$.
Lemma~\ref{plenty} and the definition of $\T_d$ therefore prove all
the assertions of Theorem~\ref{inert}. Together with the cases
settled in \S\ref{reduction}, the argument proves
Theorem~\ref{main}.\hfill$\square$

\section*{Acknowledgement}
OpenAI's GPT-6.3 Astra model was used in Codex to search the
literature, search the literature, develop the arguments for the
superspecial criterion and the separation of the real
branches, check the local norm and Hecke-fibre real point counts, and
draft the manuscript in \LaTeX.  The author is partially supported by
the National Natural Science Foundation of China grant No.~12331002
and No.~12271410.

\end{document}